\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,tikz}
\usepackage[textwidth=158mm,textheight=239mm,centering,footskip=11mm,headheight=14pt,headsep=6mm]{geometry}
\usepackage{fancyhdr,enumitem}
\definecolor{ink}{HTML}{133956}
\definecolor{teal}{HTML}{046865}
\definecolor{rust}{HTML}{9B4126}
\usepackage[colorlinks,linkcolor=ink,citecolor=teal,urlcolor=teal,bookmarksnumbered,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={One tensor approximant attains all local precision bounds asymptotically over ultrametric adelic curves},pdfauthor={OpenAI Codex (GPT-6.3 Astra, Ultra)},pdfsubject={A sharp coefficient dimension bound and attainment of the local slopes},pdfkeywords={adelic curves, tensor spectrum, ultrametric valuation, approximation, product formula, tensor rank}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[font=small,labelfont=bf]{caption}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}

\newcommand{\Q}{\mathbb Q}

\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\credit}{\par\medskip{\normalfont\normalsize OpenAI Codex (GPT-6.3 Astra, Ultra)\par}
{\normalfont\small Generated under the coordination of Floris Alderliefste\par}
{\normalfont\footnotesize Full human review and understanding of the new arguments remain unconfirmed.\par}
\smallskip{\normalfont\small 1 January 2027\par}}
\newcommand{\fp}{f^{+}}

\newcommand{\kk}{k_0}
\begin{document}
\thispagestyle{plain}
\begin{center}\color{ink}\LARGE\bfseries One tensor approximant attains all local precision\\[2pt] bounds asymptotically over ultrametric adelic curves\credit\end{center}

\begin{abstract}
For the greatest extension of a tensor spectral point, one tensor of cost at most $rb$ matches the precision of every competitor of cost at most $b$ at all ultrametric places trivial on the constants. The constants are perfect and relatively algebraically closed, and $r$ is the dimension of the span of the target entries over them. This factor is sharp even for matrices. Adapting the tensor-power argument in OpenAI's arithmetic tensor curve preprint, we attain the optimal local precision rates on a proper ultrametric adelic curve with one sequence, pointwise and in $L^1$, at a cost ratio tending to zero subexponentially. Over algebraically closed constants of characteristic zero, Pineda Montoya's adapted-basis estimate identifies these rates with his ungraded slopes.
\end{abstract}

\section{Choosing the approximant before the place}
Over $\Q(t)$ consider the matrix $\operatorname{diag}(1,t)$. A rank-one matrix keeping the first entry gains one order of precision at zero. Keeping the second gains one at infinity, relative to the pole of the target. Each choice loses the advantage of the other. How much more rank does it cost to make a single choice that works everywhere? Does the extra cost survive on taking powers?

The same question arises for tensors with the cost given by a point of Strassen's asymptotic spectrum \cite{Strassen}. OpenAI's simultaneous comparison \cite[Theorem 2.2]{ATC} bounds the sum of local precisions over number fields. In the geometric setting Pineda Montoya \cite[Lemma 15.7 and Theorem 15.8]{PM2} finds one scalar in the span of the entries that controls every valuation and uses it to bound an integral of slopes. In a different precision problem, Yan and Gan \cite[Theorem 1.2]{YG} fix a prime or the complex norm and measure slice rank at that place. We ask for an actual approximating tensor with a prescribed bound on its cost. We keep the entire space of coefficient conditions that local approximations force. The key is to bound the cost of this space as each valuation level is added.

Let $\kk\subset K$ be a perfect field of constants, relatively algebraically closed in $K$. Write $k$ for its algebraic closure inside a fixed algebraic closure of $K$. Thus $K$ and $k$ are linearly disjoint over $\kk$, by applying the intersection criterion to each finite Galois subextension. One can always take $\kk$ to be the relative algebraic closure of the prime field. A place below means a real additive valuation $v$ trivial on $\kk$, with $v(0)=+\infty$. Write
\[
 m_v(Y)=\min_i v(Y_i),\qquad \norm Y_v=\exp(-m_v(Y)).
\]
For a spectral point $f$ on tensors over $k$ of fixed order at least two, use its greatest extension to $Kk$ restricted to $K$, denoted by $\fp$. We recall and prove the specialization formula in Section~\ref{extension}. We use $\fp$ itself as cost. For a Euclidean price $w\log\fp$ of positive width $w$, a factor $r$ adds $w\log r$ to the price.

\begin{thm}\label{finite}
Let $X\ne0$ be a tensor over $K$, let $W\subset K$ be the $\kk$-span of its entries, and put $r=\dim_{\kk} W$. For every $b\ge0$ there is a tensor $D_*$ of the same format, with entries in $W$, such that
\begin{equation}\label{sim}
 \fp(D_*)\le rb,\qquad
 \norm{X-D_*}_v\le\norm{X-D}_v
 \quad\text{for all }v\text{ and all }D\text{ over }K\text{ with }\fp(D)\le b.
\end{equation}
The factor $r$ is best possible, even for rank on matrices over one proper adelic curve.
\end{thm}

For $X=T^{\otimes n}$ the dimension $r_n$ is polynomially bounded in $n$. Thus the overhead in log cost per copy tends to zero. Section~\ref{rates} identifies the limiting precision when the cost ratio tends to zero subexponentially. The limiting integrated precision is at most the height of $T$, and the matrix above attains equality. For comparison, Proposition~\ref{strict} computes both finite optimization problems on a family of direct sums. Neither result requires an arithmetic residue test. The hypothesis on the absolute values is essential to the method.

\section{The cost over a field extension}\label{extension}
A spectral point is a nonnegative function, zero at zero and one on the scalar unit, additive on direct sums at all sites, multiplicative on tensor products grouped by site, and nonincreasing under separate linear maps on the legs. It takes value at least one on nonzero tensors by extracting a nonzero entry. Scaling by a nonzero scalar preserves it and ordinary addition is subadditive by folding a direct sum.

We recall the polynomial argument of Christandl, Hoeberechts, Nieuwboer, Vrana and Zuiddam \cite[Corollary 2.4 and \S3]{CHNVZ} and the generic specialization formula of Pineda Montoya \cite[Lemma 18.1]{PM1}. In any fixed format the set $\{A:f(A)\le b\}$ is Zariski closed. In fact if $A$ is in its closure then $A^{\otimes j}$ lies in the linear span of the $j$th powers of its members. Any linear equation on powers is polynomial in the entries. With $d$ entries the span has dimension at most $(j+1)^d$ by counting monomials. Thus $f(A)^j\le(j+1)^d b^j$, and taking roots proves closedness.

For $Y$ over $Kk$, choose a finitely generated $k$-subalgebra $B\subset Kk$ containing all entries. Then
\begin{equation}\label{special}
 \fp(Y)=\sup_{x:B\to k} f(Y(x))
\end{equation}
over $k$-algebra maps. For any threshold, an upper bound on the right is equivalent to the equations of the corresponding closed sublevel holding on $Y$ in $Kk$, by density of $k$-points of $\operatorname{Spec}B$. This gives independence of $B$. Finitely many such suprema can be approached simultaneously, since the nonempty opens where strict lower bounds hold intersect on the irreducible spectrum. Hence \eqref{special} preserves products and external sums. Including the entries of the local maps in $B$ gives monotonicity.

To see maximality, expand $Y^{\otimes j}=\sum_i z_i A_i$ in a $k$-basis of the span of its entries. Its size $d_j$ is polynomially bounded in $j$. Evaluations span the dual of this space by density. Each $A_i$ is therefore a combination of at most $d_j$ evaluated powers, so $f(A_i)\le d_j\fp(Y)^j$. Any extension has value at most $d_j^2\fp(Y)^j$ on the power by folding. Take roots. At $j=1$, if $Y$ is over $K$, linear disjointness allows a $\kk$-basis of its entry span, giving in particular
\begin{equation}\label{coef}
 Y=\sum_{i=1}^{r_Y} e_i C_i \quad\Longrightarrow\quad
 f(C_i)\le r_Y\fp(Y).
\end{equation}
Here $e_i$ form that basis and the $C_i$ are arrays over $\kk$.

\section{A space of required coefficients}\label{levels}
\begin{proof}[Proof of the bound in Theorem~\ref{finite}]
The map $\lambda\mapsto\lambda(X)$ from $W^\vee$ to arrays over $\kk$, applied entrywise, is injective. For a pair $(v,D)$ in \eqref{sim} put $a=m_v(X-D)$. An array $D_*$ with entries in $W$ meets its precision requirement exactly when
\[
 \lambda(D_*)=\lambda(X)\qquad
 \text{for all }\lambda\in (W_{\ge a})^\perp,\qquad
 W_{\ge a}=\{z\in W:v(z)\ge a\}.
\]
This includes $a=+\infty$. Let $M_{\rm all}$ be the span of all these required $\lambda(X)$ for all pairs. It has dimension at most $r$. We prove
\begin{equation}\label{bound}
 f(A)\le b\dim_{\kk} M_{\rm all}\qquad(A\in (M_{\rm all})_k),
\end{equation}
where the subscript $k$ denotes extension of scalars. The point is to pay $b$ for each new independent direction even when a residue has several independent coefficients.

Finitely many pairs generate $M_{\rm all}$. For each pair choose a basis $e_i$ of $W$ adapted to the valuation, by lifting bases of successive quotients of the finite chain of subspaces $W_{\ge t}$. Thus the value of a nonzero combination is the minimum value of the terms present. In $X=\sum_i e_i C_i$ the required arrays span exactly the space generated by the $C_i$ with $v(e_i)<a$. Process the pairs in turn, and within a pair process these levels in increasing order.

Suppose the processed space $M$ has dimension $l$ and $f\le lb$ on $M_k$, true initially for zero. At level $\alpha<a$ let $V$ be the span over $\kk$ of the $C_i$ with $v(e_i)=\alpha$. Write
\[
 R=\{A\text{ over }k:f(A)\le b\},\qquad Z=\overline{R+M_k}^{\,\mathrm{Zar}}
\]
in the given format. We claim that $Z\cap V_k$ spans $V_k$.

Choose $e_j$ at this level. The array
\[
 Y=e_j^{-1}\left(D-\sum_{v(e_i)<\alpha} e_i C_i\right)
 \quad\text{has reduction}\quad
 \bar Y=\sum_{v(e_i)=\alpha}\xi_i C_i,\qquad \xi_i=\overline{e_i/e_j}.
\]
Indeed $m_v(X-D)>\alpha$. The residues $\xi_i$ are linearly independent over $\kk$ by adaptedness. Every polynomial $P$ over $k$ vanishing on $Z$ satisfies $P(Y)=0$ in $Kk$. To check this, specialize all entries, including $e_j^{-1}$ and $e_j$, in a common algebra in \eqref{special}. Each specialization of $D$ lies in $R$, a cone. The other summands have coefficients in $M_k$ after specialization. Density gives the identity.

Here is how to reduce these equations even when the residue field $\kappa_v$ does not contain $k$. The valuation ring $\mathcal O_v$ satisfies
$\mathcal O_v\otimes_{\kk} k\subset Kk$ by linear disjointness. Reduce the equations to $\kappa_v\otimes_{\kk} k$. This ring is reduced. Indeed $k$ is a union of finite separable extensions of $\kk$, each of which tensors with $\kappa_v$ to a product of fields. A $k$-linear form vanishing on $Z\cap V_k$ has some power in the sum of the ideals of $Z$ and $V_k$, by the Nullstellensatz. Its value at $\bar Y$ is therefore zero in this reduced ring. The elements $\xi_i\otimes1$ remain $k$-linearly independent after scalar extension, so the form vanishes on every $C_i$ of the level. This proves the claim.

Select $u=\dim(M+V)-l$ points of $Z\cap V_k$ forming a basis of $(M+V)_k/M_k$. An element of $M_k$ plus a linear combination of $u$ points of $R+M_k$ has cost at most $(l+u)b$, by collecting all terms in $M_k$ first. The same holds for points of $Z$ by closedness of the sublevel, taking the closure one variable at a time. This proves the induction and \eqref{bound}.

Finally take a basis $\lambda_1,\ldots,\lambda_h$ of the inverse image of $M_{\rm all}$ in $W^\vee$ and choose $w_i\in W$ with $\lambda_j(w_i)=\delta_{ij}$. Set
\[
 D_*=\sum_{i=1}^h w_i\lambda_i(X).
\]
It meets every required equation. All its specializations lie in $(M_{\rm all})_k$, so \eqref{special} and \eqref{bound} prove \eqref{sim}.
\end{proof}

The proof works for arbitrary simultaneous budgets $b_f$ on a family of spectral points. Require each competitor to meet them all and take $R$ to be the intersection of their sublevels. The induction then gives the bound $r b_f$ for each $f$ on the same $D_*$.

\section{Why the dimension factor is necessary}\label{sharp}
A proper ultrametric adelic curve here consists of a field $K$ and a measure space $(\Omega,\nu)$ of valuations for which $v(x)$ is measurable, integrable and has integral zero for every $x\ne0$ \cite[\S3.1]{CM}. We impose triviality on $\kk$ off a common null set. For the relative algebraic closure of the prime field this is automatic. In characteristic zero every nonzero integer has nonnegative value and hence value zero almost everywhere. Discard countably many null sets and use algebraicity. In positive characteristic the prime field is finite. We fix the constants before choosing the places. Compare Rodgers \cite[Calibrating the sequence-field degree]{Rod2}, where the constants in a rational sequence field are singled out by height growth.

For nonzero $Y$ the height is $h(Y)=-\int_\Omega m_v(Y)\,d\nu(v)$. It is nonnegative by comparison with any one nonzero entry. If $D\ne X$, its signed total precision gain is
\begin{equation}\label{signed}
 \int_\Omega\big(m_v(X-D)-m_v(X)\big)\,d\nu(v)=h(X)-h(X-D).
\end{equation}
All integrals in \eqref{signed} exist since the arrays have finitely many entries. In the next examples take $\kk=k$ algebraically closed, $K=k(t)$, with the orders at the points of the projective line, all of weight one. The product formula follows by factoring rational functions. On this curve a nonzero array has height zero exactly when it is a scalar times a constant array. Indeed, divide by a nonzero entry. The local minima are then nonpositive and can sum to zero only if the resulting entries have no poles.

\begin{proof}[Proof of sharpness in Theorem~\ref{finite}]
Choose $r$ distinct $a_i\in k$, and let $L_i(t)$ be the Lagrange basis of polynomials of degree at most $r-1$ with $L_i(a_j)=\delta_{ij}$. For any positive integer $b$, put $X=\sum_i L_i E_i$, where $E_i$ are disjoint identity blocks of size $b$ on the diagonal of an $rb$ by $rb$ matrix. Here $\fp$ is rank by row and column reduction. The coefficient dimension is $r$. The zero competitor forces each entry of $D_*$ to be a polynomial of degree at most $r-1$, by testing at every finite point and then at infinity. At $a_i$ the competitor $E_i$ forces $D_*(a_i)=E_i$. Interpolation gives $D_*=X$, even without imposing the entry span condition. Its cost is $rb$. The same example works at any order by using disjoint diagonal unit tensors, since invertible diagonal scalings preserve their cost.
\end{proof}

\paragraph{Strict saving.}
If $\fp(X)>rb$, \eqref{sim} improves to $\fp(D_*)\le(r-1)b$. Indeed, if $M_{\rm all}$ had dimension $r$, the construction would give $D_*=X$. The next calculation shows that $r-1$ is sharp even if one asks only to match the total of the best local gains.

\begin{prop}\label{strict}
Use $K=k(\mathbb P^{r-1})$, $r\ge2$, with orders at prime divisors weighted by their degrees. Let $A_i$ be nonzero constant tensors of the same order, $b_i=f(A_i)$, and use homogeneous coordinates $x_1,\ldots,x_r$. Put
\[
 F=\prod_{i=1}^r x_i,\qquad
 X=\bigoplus_{i=1}^r (F/x_i)A_i
 \quad\text{in the chart } x_r=1.
\]
At budget $0\le c<\sum_i b_i$, write $R(c)$ for the integral of the pointwise supremum of $m_v(X-D)-m_v(X)$ over $\fp(D)\le c$, and $B(c)$ for the supremum of the signed integral \eqref{signed} under the same constraint. Then
\begin{equation}\label{profiles}
 R(c)=\#\{i:b_i\le c\},\qquad
 B(c)=\max\left\{|J|:\sum_{i\in J} b_i\le c\right\}.
\end{equation}
\end{prop}
\begin{proof}
Factoring quotients of homogeneous polynomials of equal degree gives the product formula. Any nonzero array of rational functions can be written as a scalar times a homogeneous polynomial array with no common factor. Its height is the degree of that array, since dehomogenizing gives polynomials with no common affine divisor, at least one of full degree, and only the hyperplane at infinity contributes. In particular $h(X)=r-1$ and $\fp(X)=\sum_i b_i$.

At any prime divisor use a chart whose denominator is a unit at the generic point, multiplying target and competitor by the same scalar to change charts. Away from the coordinate hyperplanes, positive gain would identify the reduction of $D$ with a direct sum of all the blocks with nonzero scalars. This is impossible by \eqref{special}. More explicitly, on the divisor take a $k$-point where these entries are regular and the scalars nonzero. Such a point exists in a nonempty open set of the divisor. At $x_i=0$ only block $i$ survives, so gain one requires $b_i\le c$ and is attained by keeping just that block. Gain two is impossible. Multiply on the first leg by $x_j$ on block $j$ and divide the whole array by $F$. This loses at most one order there, and transforms the target to $Y=\bigoplus_j A_j$. The transformed competitor would specialize to $Y$. This proves the formula for $R$.

Keeping the blocks in $J$ gives gain $|J|$ in \eqref{signed}, since the remaining blocks have a common factor $\prod_{j\in J}x_j$ and no further common factor. For the upper bound write the nonzero error homogeneously as $X-D=gC$, with $C$ a coprime polynomial array of degree $e=h(X-D)$. Here we lift to the independent variables $x_1,\ldots,x_r$ by homogenizing both $X$ and $D$ to degree $r-1$, so $g$ is rational homogeneous of degree $r-1-e$. Adjoining the independent scale $x_r$ does not change \eqref{special}, and scaling is free.

Perform the same first-leg multiplication and division by $F$. The transformed competitor is
\[
 Y-C'/H,\qquad H=F/g,
\]
where $C'$ is $C$ multiplied on its first leg by $x_j$ on block $j$, including entries off the block diagonal. The rational function $H$ is a homogeneous polynomial of degree $e+1$. Indeed if $H=P/Q$ in lowest terms with nonconstant $Q$, evaluation at a zero of $Q$ off $P=0$ specializes $Y-QC'/P$ to $Y$, impossible by \eqref{special}. Such a point exists by coprimality and the Nullstellensatz.

Choose a monomial of $H$ and let $J$ be the complement of its variable support. Setting $x_j=0$ for $j\in J$ leaves a nonzero polynomial. Specialize the remaining variables away from its zeros and restrict all legs to the blocks in $J$. There $C'$ vanishes, giving $\sum_{j\in J}b_j\le c$. Since $e+1\ge r-|J|$, the signed gain $r-1-e$ is at most $|J|$. This proves \eqref{profiles}.
\end{proof}

The entry span has dimension $r$ by the distinct monomials. Take $b_1=\cdots=b_{r-1}=b<b_r$, for example with diagonal units. Then $R(b)=r-1$, and the least budget at which one approximant attains this signed total is $(r-1)b$. The strict saving is genuine since $\fp(X)>rb$.

\section{Attainment of the local slopes}\label{rates}
Fix $T\ne0$, put $a=\log\fp(T)$, $m=m_v(T)$ and $X_n=T^{\otimes n}$. For $s\ge0$ use the weighted cost
\[
 U_{v,s}(Y)=\inf_{Y=\sum_l b_l A_l}\sum_l e^{-s v(b_l)}f(A_l)
 \qquad(b_l\in K^\times,\ A_l\text{ over }\kk).
\]
Set $U_{v,s}(0)=0$. This is subadditive and submultiplicative by concatenating and multiplying expressions. Define
\begin{equation}\label{slopes}
 p_v(s)=\lim_{n\to\infty}\frac1n\log U_{v,s}(X_n),\qquad
 d_v=\sup_{s>0}\left(\frac{a-p_v(s)}s-m\right).
\end{equation}
For $0<q<1$, consider $K$-tensors $D$ with $\fp(D)\le q e^{na}$ and their relative gains
\[
 g_n(v,D)=\frac{m_v(X_n-D)-nm_v(T)}n .
\]
They are finite since $D\ne X_n$. Zero is a permitted competitor. We will take suprema over these $D$, allowing the choice to depend on $v$ only when the supremum is inside the integral.

\begin{thm}\label{limit}
The limit in \eqref{slopes} exists, $d_v=-p_v'(0+)-m\ge0$, and on a proper ultrametric adelic curve as above $d_v$ is measurable with $\int d_v\,d\nu\le h(T)$. Suppose $0<q_n<1$, $q_n\to0$, $\log(1/q_n)=o(n)$. There are $D_n$ satisfying the budget for $q_n$ such that at every place trivial on $\kk$,
\begin{equation}\label{attain}
 g_n(v,D_n)\longrightarrow d_v,\qquad
 \sup_D g_n(v,D)\longrightarrow d_v.
\end{equation}
The convergence is in the extended reals pointwise and in $L^1$ for the common sequence. In particular
\begin{equation}\label{int}
 \lim_n\sup_D\int g_n(v,D)\,d\nu
 =\lim_n\int^{*}\sup_D g_n(v,D)\,d\nu
 =\int d_v\,d\nu .
\end{equation}
The star denotes the upper integral. The same equalities hold with $q_n=e^{-\delta n}$ if one first takes either limit inferior or limit superior in $n$ and then lets $\delta\downarrow0$.
\end{thm}

\paragraph{Relation to the earlier slope.}
Pineda Montoya's Theorem 15.8 \cite{PM2} gives the integral upper bound for the slopes of his greatest valued extensions, including prescribed means of graded degrees over algebraically closed constants of characteristic zero. In the ordinary ungraded case our $p_v$ agrees with his price divided by the width, with scale $ws$ there for width $w$. We verify this identification below using his adapted-basis estimate. The proof of Theorem~\ref{limit} itself uses only \eqref{special} and elementary weighted costs. The additional content of \eqref{attain} is that one can attain those slopes by actual approximations at all places together.

\begin{proof}[Proof of Theorem~\ref{limit}]
For an adapted basis as in \eqref{coef}, put $M(Y)=\max_i e^{-s v(e_i)} f(C_i)$. For $Y\ne0$ we have
\begin{equation}\label{weighted}
 e^{-s m_v(Y)}\le M(Y)\le U_{v,s}(Y)\le r_Y M(Y)
 \le r_Y^2\fp(Y)e^{-s m_v(Y)} .
\end{equation}
Indeed, every $C_i$ is nonzero and the least basis value equals $m_v(Y)$. To bound $M(Y)$ by an arbitrary expression for $Y$, extend the adapted basis to the span including the $b_l$ by extending bases of the graded quotients. In the expansion of $b_l$, any $e_i$ occurring has $v(e_i)\ge v(b_l)$. Fold the corresponding $A_l$ to bound $f(C_i)$. The adapted expression gives the next inequality, and \eqref{coef} gives the last.

Fekete's lemma and \eqref{weighted} give the limit, with $-sm\le p_v(s)\le a-sm$, since $r_{X_n}\le(n+1)^d$ for $d$ entries of $T$. At zero, folding gives $U_{v,0}(Y)\ge\fp(Y)$, so $p_v(0)=a$. Replacing $U$ by $M$ leaves the limit unchanged. Each normalized logarithm of $M$ is a maximum of affine functions of $s$, so $p_v$ is convex. This proves the derivative formula, allowing $+\infty$ for $d_v$.

For the comparison just mentioned, in the setting of \cite[proof of Lemma 15.7]{PM2}, the valued price at width one on $Y$ for $|\cdot|=e^{-s v}$ is at least $\log M(Y)-\log(4(r_Y+1))$ by the adapted-basis inequality and at most $\log M(Y)+\log r_Y$ by folding. On $X_n$ both logarithmic losses are $o(n)$. Additivity of that price on powers gives the identification.

\medskip\noindent\emph{Upper bound at one place.}
We use the retained words in \cite[\S2.2]{ATC} and \cite[Proposition 2.3]{Rod}, with the re-expansion of Nilsson \cite[Lemma 2]{Nil}. Fix $n,q,D$ and assume $g=g_n(v,D)>0$. Set $X=X_n$, $E=X-D$ and choose $z>1$ and $0<\rho<1$ so that $z^{-\rho}(1+zq)=e^{-\gamma}<1$. This is possible for any $q<1$ by first taking $z$ large. In $(D+E)^{\otimes j}$ retain just the words with at least $\lceil\rho j\rceil$ occurrences of $D$, calling the sum $C_j$ and the remainder $Z_j$. Re-expand each retained $E=X-D$. Terms with the same final $D$ positions combine to one scalar multiple of a word in $D,X$. A vanishing scalar only reduces the bound. Thus
\[
 \fp(C_j)\le e^{nja}\sum_{l\ge\rho j}\binom jl q^l
 \le e^{nja-\gamma j},\qquad
 \fp(Z_j)\le e^{nja}(1+e^{-\gamma j}).
\]
Since $m_v(D)\ge nm$, the retained sum has minimum value at least $njm$. Each omitted word uses at least $(1-\rho)j$ errors, so $m_v(Z_j)\ge njm+(1-\rho)jng$. The entry spans of both arrays have dimension polynomial in $j$, by counting monomials in the fixed entries of $D,X$. Use \eqref{weighted} on both and add, omitting any zero term. Dividing log cost by $nj$ and passing to the limit gives
\[
 p_v(s)\le a-sm-\min\{\gamma/n,s(1-\rho)g\}.
\]
Let $s\downarrow0$. We obtain $(1-\rho)g\le d_v$. For $q$ small one can take $z=e$ and $\rho=e q$, since $\log(1+e q)<e q$. This gives the required upper limit simultaneously for all competitors.

\medskip\noindent\emph{A common sequence.}
Let $W_n$ be the span of the entries of $X_n$ and $r_n=\dim W_n$. Set $\eps_n=n^{-1}\log(r_n/q_n)$. Following the low-cost coefficient space in \cite[Lemma 15.7]{PM2}, take the span in $W_n^\vee$ of all $\lambda$ with $f(\lambda(X_n))\le e^{n(a-\eps_n)}$. Choose a basis from these generators, and project as in Section~\ref{levels}, using dual elements in $W_n$. This gives $D_n$ of cost at most $r_n e^{n(a-\eps_n)}=q_n e^{na}$. In any adapted expansion of $X_n$, each coordinate form meeting this threshold annihilates $X_n-D_n$. Its nonzero coefficients therefore occur only at indices $i$ for which
\[
 \frac{v(e_i)}n\ge
 \frac{a-\eps_n-n^{-1}\log U_{v,s}(X_n)}s\qquad(s>0)
\]
by \eqref{weighted}. All entries of the error belong to $W_n$, so $g_n(v,D_n)\ge0$. Taking the lower limit for each $s$ and then the supremum proves \eqref{attain}.

The common gains are measurable. Thus so is their limit on the conull domain, taking the value zero on the discarded null set. Fatou's lemma and \eqref{signed} give $\int d_v\,d\nu\le h(T)$. Eventually the common gains and the local suprema lie between zero and $d_v/(1-e q_n)$. Dominated convergence for the common gains and this measurable majorant give \eqref{int}, including the upper integral.

For $q_n=e^{-\delta n}$ the same proof gives a common lower limit at least
$\max\{0,\sup_{s>0}((a-p_v(s)-\delta)/s-m)\}$. To avoid a measurability assumption on this supremum, take any sequence $\delta_j\downarrow0$ and use the measurable lower limits of the corresponding common gains. They converge pointwise to $d_v$ by the lower bound and the upper estimate. Fatou's lemma first in $n$, then in $j$, gives the lower bound in \eqref{int} in the indicated order of limits. The upper estimate is unchanged.
\end{proof}

\section{Equality on the projective line}
Return to $T=\operatorname{diag}(1,t)$ on $\Q(t)$, with the divisorial product formula on $\mathbb P^1_{\Q}$ and residue degrees as weights. Factoring polynomials gives the product formula. We have $h(T)=1$ and $\fp(T)=2$. In $X_n$ the monomial $t^j$ occurs $\binom nj$ times on the diagonal. For $0<c<1/2$ retain only the entries with $j<cn$ or $j>(1-c)n$ in a single diagonal matrix $D$. Then
\[
 \operatorname{rank}D\le 2(n+1)e^{n H(c)},\qquad
 H(c)=-c\log c-(1-c)\log(1-c)<\log 2.
\]
Indeed $\binom nj\le e^{nH(j/n)}$ by bounding a term in the binomial expansion of one, with $H(0)=H(1)=0$. For large $n$ the least and greatest exponents omitted give gain $\lceil cn\rceil/n$ per copy at both zero and infinity, and the gain elsewhere is zero. Let $c$ tend to $1/2$ from below. Theorem~\ref{limit} gives $\int d_v\,d\nu=1$, and $d_0=d_\infty=1/2$ since both are at least $1/2$. This equality is obtained on a curve all of whose places are trivial on the rational constants.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.91cm,y=.0042cm,font=\small]
\draw[black!14] (-.62,495)--(12.62,495);
\draw[black!14] (-.62,924)--(12.62,924);
\foreach \x/\y in {0/1,1/12,2/66,3/220,4/495,5/792,6/924,7/792,8/495,9/220,10/66,11/12,12/1}{
 \ifnum\x<3\def\shadecol{teal}\else\ifnum\x>9\def\shadecol{teal}\else\def\shadecol{ink!28}\fi\fi
 \fill[\shadecol] (\x-.31,0) rectangle (\x+.31,\y);
 \draw[\shadecol,line width=.65pt] (\x-.31,\y)--(\x+.31,\y);
 \node[above,text=ink,font=\footnotesize] at (\x,\y) {$\y$};
 \node[below] at (\x,-18) {$\x$};
}
\draw[black!60] (-.6,-14)--(12.65,-14) node[right] {$j$};
\draw[densely dashed,teal] (2.5,-25)--(2.5,715);
\draw[densely dashed,teal] (9.5,-25)--(9.5,715);
\node[text=teal,align=center] at (.95,620) {Keep $79$\\near zero};
\node[text=teal,align=center] at (11.05,620) {Keep $79$\\near infinity};
\draw[<->,ink] (2.58,1090)--(9.42,1090) node[midway,fill=white] {Error supported on $3\le j\le9$};
\end{tikzpicture}
\caption{Multiplicities of $t^j$ in $T^{\otimes 12}$ for $c=1/4$. The two tails together have rank $158$ out of $4096$. The error starts at order $3$ at zero and has pole order $9$ instead of $12$ at infinity. Each place gains three orders.}
\end{figure}

The finite factor bounds concern simultaneous domination and the limiting result concerns ordinary powers. Neither argument treats Archimedean norms, arbitrary extensions of the character, or a prescribed nontrivial grading.


\small
\begin{thebibliography}{99}
\bibitem{CM} H. Chen and A. Moriwaki, \href{https://webusers.imj-prg.fr/~huayi.chen/Recherche/adelic_curve.pdf}{Arakelov geometry over adelic curves}, \S3.1.
\bibitem{CHNVZ} M. Christandl, K. Hoeberechts, H. Nieuwboer, P. Vrana and J. Zuiddam, \href{https://arxiv.org/abs/2411.15789v2}{Asymptotic tensor rank is characterized by polynomials}, \href{https://arxiv.org/abs/2411.15789v2}{arXiv:2411.15789v2}, Corollary 2.4 and \S3.
\bibitem{PM1} S. Pineda Montoya, \href{https://hexagonmath.org/2612.13611v1}{Tannakian spectra and valued extensions}, Hexagon 2612.13611v1, Lemma 18.1, equation (18.1), and \S21. The author credits ChatGPT and Codex with contributions to the mathematics and exposition in this and the following paper.
\bibitem{PM2} S. Pineda Montoya, \href{https://hexagonmath.org/pdf/2612.13612v1#page=61}{Adelic comparisons at prescribed means}, Hexagon 2612.13612v1, \S15, especially Lemma 15.7 and Theorem 15.8.
\bibitem{ATC} OpenAI, \href{https://github.com/openai/math/blob/a2bbc6fd79ca59f967fa6599169d1e688ca75185/preprints/The-arithmetic-tensor-curve-December-30-2026/I/paper.tex#L1149-L1374}{The arithmetic tensor curve and the zeros of Euler products}, I, 30 December 2026, \S2, Definition 2.1 and Theorem 2.2.
\bibitem{Rod} J. Rodgers, \href{https://doi.org/10.5281/zenodo.25228539}{A fixed-prime criterion for adelic tensor comparison}, \S2, Zenodo 25228539. The author describes extensive AI use in research and writing.
\bibitem{Nil} W. Nilsson, \href{https://certxiv.org/pdf/certxiv:2612.00158v2.pdf}{One precision rate for arithmetic tensor comparison}, CertXiv 2612.00158v2. Comparison and formal proofs by ChatGPT (GPT-6.3 Astra), further work and writing by Codex under Nilsson's direction.
\bibitem{Strassen} V. Strassen, \href{https://doi.org/10.1515/crll.1988.384.102}{The asymptotic spectrum of tensors}, J. reine angew. Math. 384 (1988), 102--152.
\bibitem{Rod2} J. Rodgers, \href{https://hexagonmath.org/2612.03641v1}{A common arithmetic geometry of integral images: prime returns, adelic comparison and arithmetic motion}, Hexagon 2612.03641v1, \href{https://doi.org/10.5281/zenodo.25318868}{Zenodo 25318868}.
\bibitem{YG} R. Yan and T. Gan, \href{https://arxiv.org/abs/2612.27001}{Approximate slice rank at finite and infinite places}, \href{https://arxiv.org/abs/2612.27001}{arXiv:2612.27001}, Theorem 1.2.
\end{thebibliography}
\end{document}